\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{
 hidelinks,
 pdftitle={The parameter sequences for which the Halpern iteration converges in Hilbert spaces},
 pdfauthor={Bogdan Dumitru},
 pdfsubject={A necessary and sufficient condition for strong convergence of the Halpern iteration}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\DeclareMathOperator{\Fix}{Fix}

\title{The parameter sequences for which the Halpern iteration converges
in Hilbert spaces}
\author{Bogdan Dumitru\thanks{Faculty of Mathematics and
Computer Science, University of Bucharest, Romania.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We characterize the sequences $(\lambda_n)$ in $[0,1]$ for which the
Halpern iteration $x_{n+1}=\lambda_nu+(1-\lambda_n)Tx_n$ converges
strongly to a fixed point for every nonexpansive self-map $T$ of a closed
convex subset of a Hilbert space that has a fixed point, every anchor $u$
and every starting point. In dimension at least two, the condition is that
an explicit exponential sum with weights built from $(\lambda_n)$
converges to $0$ for each angle in $(0,2\pi)$. Equivalently, the sequence
works for all nonexpansive maps as soon as it works for the rotations of
one plane. This solves, in Hilbert spaces, a problem of Reich on
necessary and sufficient conditions for convergence. The condition lies
strictly between a necessary condition of Suzuki and a sufficient
condition of Wittmann. The new examples include
$\lambda_n=(1+\frac12\varepsilon_n)/(n+2)$, where $(\varepsilon_n)$ is
the Thue-Morse sequence or a typical sequence of random signs. The
characterization has been verified in Lean.
\end{abstract}

\section{Introduction and results}

Let $H$ be a real Hilbert space, let $C\subseteq H$ be nonempty, closed
and convex, and let $T\colon C\to C$ be nonexpansive, that is,
$\norm{Tx-Ty}\le\norm{x-y}$ for $x,y\in C$. We assume that the set
$\Fix(T)$ of fixed points is nonempty. This set is closed and convex.
Given an anchor $u\in C$, a starting point $x_0\in C$ and parameters
$\lambda_n\in[0,1]$, the Halpern iteration~\cite{Halpern67} is
\begin{equation}\label{eq:halpern}
 x_{n+1}=\lambda_nu+(1-\lambda_n)Tx_n\qquad(n\ge0).
\end{equation}
We call $(\lambda_n)$ \emph{acceptable in $H$} if $(x_n)$ converges
strongly to a fixed point of $T$ for all $C$, $T$, $u$ and $x_0$ as above.
Halpern called a sequence acceptable if it has this property in every
Hilbert space~\cite{Halpern67,ACX13}. Such a sequence satisfies
\begin{equation}\label{eq:C12}
 \lambda_n\to0\qquad\text{and}\qquad\sum_{n=0}^\infty\lambda_n=\infty.
\end{equation}
These conditions go back to Halpern~\cite{Halpern67}, who proved the second
one in the form $\prod_{n}(1-\lambda_n)=0$. The two forms are equivalent if
$\lambda_n<1$ for all $n$~\cite{Suzuki09}.
Reich~\cite{Reich74,Reich83} asked for the necessary and sufficient
conditions on $(\lambda_n)$. We quote the problem in the formulation
of~\cite[Problem~2]{Suzuki09}: \emph{What are the sufficient and necessary
conditions concerning $\{\alpha_n\}$?} Here $\alpha_n$ is our $\lambda_n$.
Suzuki~\cite{Suzuki09} studied the problem in Hilbert spaces, showed that
the two conditions in~\eqref{eq:C12} are not sufficient, and described the
problem as still open. Al-Rumaih, Chebbi and Xu~\cite{ACX13} again recorded
it as open in 2013.

Several additional conditions are known to be sufficient together
with~\eqref{eq:C12}. Among them are
$\sum\abs{\lambda_{n+1}-\lambda_n}<\infty$, due to
Wittmann~\cite{Wittmann92}, and $\lambda_n/\lambda_{n+1}\to1$, due to
Xu~\cite{Xu02}. Suzuki's results are formulated in terms of the weights
\begin{equation}\label{eq:weights}
 w_{k,n}=\lambda_k\prod_{j=k+1}^n(1-\lambda_j)\qquad(0\le k\le n).
\end{equation}
He proved that a second condition of Wittmann, which is essentially
\begin{equation}\label{eq:C9}
 \sum_{k=1}^n\abs{w_{k,n}-w_{k-1,n}}\to0,
\end{equation}
is the weakest of the sufficient conditions known at the time. He also
proved that the following condition is necessary and is stronger
than~\eqref{eq:C12}: for every integer $m\ge2$ and every residue $r$
modulo $m$,
\begin{equation}\label{eq:C8}
 \sum_{\substack{0\le k\le n\\ k\equiv r\,(\mathrm{mod}\ m)}}w_{k,n}
 \to\frac1m .
\end{equation}
We give a condition that is both necessary and sufficient. It lies strictly
between~\eqref{eq:C9} and~\eqref{eq:C8}.

For $\theta\in\R$ and $n\ge0$ put
\begin{equation}\label{eq:S}
 S_n(\theta)=\sum_{k=0}^nw_{k,n}e^{-\ii k\theta}
 =\sum_{k=0}^n\lambda_k
 \Bigl(\prod_{j=k+1}^n(1-\lambda_j)\Bigr)e^{-\ii k\theta}.
\end{equation}
Equivalently, $S_n(\theta)=(1-\lambda_n)S_{n-1}(\theta)
+\lambda_ne^{-\ii n\theta}$ with $S_{-1}(\theta)=0$.

\begin{theorem}\label{thm:main}
Let $H$ be a real Hilbert space of dimension at least two, finite or
infinite, and let $(\lambda_n)$ be a sequence in $[0,1]$ that is not
identically zero. The sequence $(\lambda_n)$ is acceptable in $H$ if and
only if
\begin{equation}\label{eq:C3}
 S_n(\theta)\to0\quad\text{as }n\to\infty,\qquad
 \text{for every }\theta\in(0,2\pi).
\end{equation}
In this case $(x_n)$ converges to the point of $\Fix(T)$ nearest to $u$.
In $H=\R$ a sequence $(\lambda_n)$ in $(0,1)$ is acceptable if and only if
$\sum\lambda_n=\infty$ and $S_n(\pi)\to0$.
\end{theorem}

Convergence in~\eqref{eq:C3} is required for each $\theta$ separately. No
uniformity in $\theta$ is assumed. Condition~\eqref{eq:C3}
implies~\eqref{eq:C12}, as Lemma~\ref{lem:redundant} shows. Suzuki's
condition~\eqref{eq:C8} is equivalent to $S_n(\theta)\to0$ for the rational
multiples $\theta$ of $2\pi$ in $(0,2\pi)$, as we show in
Proposition~\ref{prop:suzuki}. The proof of
necessity uses only linear maps on $H$, which gives the following
reformulation.

\begin{corollary}\label{cor:test}
Let $\dim H\ge2$ and let $E\subseteq H$ be a plane with orthogonal
projection $P_E$. A sequence in $[0,1]$ is acceptable in $H$ if and only
if the Halpern iteration converges to $0$, for all $u,x_0\in H$, for the
maps $T=R_\theta P_E$ with $\theta\in(0,2\pi)$, where $R_\theta$ is the
rotation of $E$ by the angle $\theta$.
\end{corollary}

In particular, acceptability does not depend on the space $H$ as long as
$\dim H\ge2$, and it agrees with Halpern's notion.

\paragraph{Related work.}
Suzuki's proof that~\eqref{eq:C8} is necessary uses cyclic permutations of
coordinates, whose eigenvalues are roots of unity. The rotations used here
give all angles. The formula for the Halpern iteration of a rotation, on
which our proof of necessity is based, also appears in a recent preprint of
Shehu~\cite{Shehu26}, where it is used to compare convergence rates of
parameter sequences. For the differential inclusion
$-u'\in Au+\varepsilon(t)u$ with a maximal monotone operator $A$, Cominetti,
Peypouquet and Sorin~\cite{CPS08} proved strong convergence if
$\varepsilon(t)\to0$, $\int\varepsilon=\infty$ and $\varepsilon$ has bounded
variation, and gave a counterexample for functions $\varepsilon$ of
unbounded variation. For averaged maps, condition~\eqref{eq:C12} is
necessary and sufficient~\cite{CC06,Suzuki07}; see
Remark~\ref{rem:averaged}.

\paragraph{Method.}
The usual proofs show first that $\norm{x_n-Tx_n}\to0$, which is where a
condition on the differences $\lambda_{n+1}-\lambda_n$ enters. We do not
use this route. We consider weighted averages of the iterates over blocks
of indices on which $\sum\lambda_j$ is about $\delta$. Correlations of the
iterates over such blocks converge to a stationary sequence, which has a
spectral measure $\mu$ on the circle. Nonexpansiveness makes the
correlations between a fixed early block and a late block almost monotone,
up to an error of order $\delta$. The monotonicity allows us to
use~\eqref{eq:C3} on the early block, with dominated convergence in
$L^2(\mu)$. The conclusion is that the weak limits of the block averages
are almost fixed by $T$.

Section~\ref{sec:necessity} proves necessity.
Section~\ref{sec:sufficiency} proves sufficiency.
Section~\ref{sec:examples} compares~\eqref{eq:C3} with the known conditions,
describes sequences of the form $(1+e_n)/(n+2)$, and discusses averaged
maps.

\section{Necessity}\label{sec:necessity}

In this section $\dim H\ge2$ until stated otherwise. Let
$T=R_\theta P_E$ with $\theta\in(0,2\pi)$, as in
Corollary~\ref{cor:test}. Then $\Fix(T)=\{0\}$. Identify $E$ with the
complex plane, so that $R_\theta$ is multiplication by $e^{\ii\theta}$,
and take $u=1$. For $x_0\in E$,
\begin{equation}\label{eq:rotation}
 x_{n+1}=\sum_{k=0}^n\lambda_k
 \Bigl(\prod_{j=k+1}^n(1-\lambda_j)\Bigr)e^{\ii(n-k)\theta}
 +\Bigl(\prod_{j=0}^n(1-\lambda_j)\Bigr)e^{\ii(n+1)\theta}x_0 .
\end{equation}
With $x_0=0$ we obtain $\abs{x_{n+1}}=\abs{S_n(\theta)}$. If the iteration
converges to $0$ for all these maps, then~\eqref{eq:C3} holds. This proves
necessity in Theorem~\ref{thm:main} for $\dim H\ge2$, and it shows that
Corollary~\ref{cor:test} follows from Theorem~\ref{thm:main}. The sequence
that is identically zero is not acceptable, because then
$x_n=R_\theta^nx_0$ for $x_0\in E$.

Let $H=\R$, $T=-I$ and $\lambda_n\in(0,1)$. Equation~\eqref{eq:rotation} holds with
$\theta=\pi$ and $x_0\in\R$, and $x_0=0$ gives $S_n(\pi)\to0$. Subtracting
the iterations started at $x_0=1$ and at $x_0=0$ gives
$\prod_{j=0}^n(1-\lambda_j)\to0$, that is, $\sum\lambda_n=\infty$.

\begin{lemma}\label{lem:redundant}
If $S_n(\theta)\to0$ for one $\theta\in\R$, then $\lambda_n\to0$.
If~\eqref{eq:C3} holds and $(\lambda_n)$ is not identically zero, then
$\sum\lambda_n=\infty$. The second assertion remains true if
$S_n(\theta)\to0$ is assumed only for a dense set of $\theta\in(0,2\pi)$.
\end{lemma}

\begin{proof}
The recursion for $S_n(\theta)$ gives
$\lambda_n\le\abs{S_n(\theta)}+\abs{S_{n-1}(\theta)}$, which proves the
first assertion. Suppose that $\sum\lambda_n<\infty$. By dominated
convergence for series, $S_n(\theta)$ converges for every $\theta$ to
\[
 S_\infty(\theta)=\sum_{k=0}^\infty\lambda_k
 \Bigl(\prod_{j=k+1}^\infty(1-\lambda_j)\Bigr)e^{-\ii k\theta},
\]
and $S_\infty$ is continuous because $\sum\lambda_k<\infty$. We have
$S_\infty(0)=1-\prod_{j=0}^\infty(1-\lambda_j)>0$, because some $\lambda_j$
is positive. Hence $S_\infty(\theta)\ne0$ for all small $\theta>0$, and
$S_n(\theta)\to0$ fails for these $\theta$.
\end{proof}

\begin{remark}
In $H=\R$ the condition $\sum\lambda_n=\infty$ cannot be omitted. Let
$\lambda_{2m}=2^{-m-1}$ and
$\lambda_{2m+1}=\lambda_{2m}/(1+\lambda_{2m})$ for $m\ge0$. By induction
$S_{2m}(\pi)=\lambda_{2m}$ and $S_{2m+1}(\pi)=0$, so $S_n(\pi)\to0$,
whereas $\sum\lambda_n<\infty$.
\end{remark}

\section{Sufficiency}\label{sec:sufficiency}

Assume~\eqref{eq:C3} and that $(\lambda_n)$ is not identically zero.
Then~\eqref{eq:C12} holds by Lemma~\ref{lem:redundant}. Let $C,T,u,x_0$ be as in the introduction, and let $p$ be the point of $\Fix(T)$ nearest to $u$.
Replacing $C$ by $C-p$ and $T$ by $x\mapsto T(x+p)-p$, we may assume that
$p=0$. Then $T0=0$ and
\begin{equation}\label{eq:VI}
 \ip uq\le0\qquad\text{for every }q\in\Fix(T).
\end{equation}
We have to show that $x_n\to0$.

\subsection{Basic inequalities}

Let $R=\max(\norm u,\norm{x_0})$. By induction, $\norm{x_n}\le R$ and
$\norm{Tx_n}\le R$. Hence $\norm{x_{n+1}-Tx_n}\le2R\lambda_n$. By
convexity of the squared norm,
\begin{equation}\label{eq:norms}
 \norm{x_{n+1}}^2\le\norm{x_n}^2+R^2\lambda_n .
\end{equation}
If $q\in C$ and $\norm q\le R$, then
$\norm{x_{n+1}-Tq}\le\norm{x_n-q}+2R\lambda_n$, and consequently
\begin{equation}\label{eq:point}
 \norm{x_{n+1}-Tq}^2\le\norm{x_n-q}^2+12R^2\lambda_n .
\end{equation}
In the same way,
$\norm{x_{n+1}-x_{m+1}}\le\norm{x_n-x_m}+2R(\lambda_n+\lambda_m)$ and
\begin{equation}\label{eq:pairs}
 \norm{x_{n+1}-x_{m+1}}^2\le\norm{x_n-x_m}^2
 +16R^2(\lambda_n+\lambda_m).
\end{equation}
Finally, $\norm{a+b}^2\le\norm a^2+2\ip b{a+b}$ with
$a=(1-\lambda_n)Tx_n$ and $b=\lambda_nu$ gives
\begin{equation}\label{eq:recursion}
 \norm{x_{n+1}}^2\le(1-\lambda_n)\norm{x_n}^2
 +2\lambda_n\ip u{x_{n+1}} .
\end{equation}

\subsection{Blocks}

Let $A=\limsup\norm{x_n}^2$, and suppose for contradiction that $A>0$.
Choose $m_1<m_2<\cdots$ with $\norm{x_{m_\ell+1}}^2\to A$. Fix
$\delta\in(0,1]$. For large $\ell$ let $n_\ell$ be the largest index with
$\sum_{j=n_\ell}^{m_\ell}\lambda_j\ge\delta$, and put
$I_\ell=\{n_\ell,\dots,m_\ell\}$. By~\eqref{eq:C12}, $n_\ell\to\infty$ and
$\sum_{j\in I_\ell}\lambda_j\to\delta$. For $j\in I_\ell$ let
\[
 w_j^\ell=\lambda_j\prod_{h=j+1}^{m_\ell}(1-\lambda_h),\qquad
 \sigma_\ell=\sum_{j\in I_\ell}w^\ell_j
 =1-\prod_{h\in I_\ell}(1-\lambda_h),\qquad
 \alpha_j^\ell=w_j^\ell/\sigma_\ell .
\]
Then $\sigma_\ell\ge1-e^{-\delta}$ and $\sum_{j\in I_\ell}\alpha^\ell_j=1$.
Since $w_j^\ell\le\lambda_j$,
\begin{equation}\label{eq:small}
 \max_{j\in I_\ell}\alpha_j^\ell\to0\qquad(\ell\to\infty).
\end{equation}
We write $\mathbf E_\ell f(j)=\sum_{j\in I_\ell}\alpha_j^\ell f(j)$.
Expressions such as $x_{j+s}$ with $j\in I_\ell$ and a fixed negative
integer $s$ are defined for large $\ell$, because $n_\ell\to\infty$.

Iterating~\eqref{eq:recursion} over $I_\ell$ gives
$\norm{x_{m_\ell+1}}^2\le(1-\sigma_\ell)\norm{x_{n_\ell}}^2
+2\sigma_\ell\,\mathbf E_\ell\ip u{x_{j+1}}$. Since
$\norm{x_{n_\ell}}^2\le A+o(1)$ and $\sigma_\ell$ is bounded below,
\begin{equation}\label{eq:lower}
 \liminf_{\ell\to\infty}\mathbf E_\ell\ip u{x_{j+1}}\ge\tfrac12A .
\end{equation}

We use the following fact repeatedly. Let $f_\ell$ be real functions on
the integers that are bounded on $\{n_\ell,\dots,m_\ell+1\}$ by a constant
independent of $\ell$, and for which the sum of the positive increments
$f_\ell(j+1)-f_\ell(j)$, $j\in I_\ell$, is bounded by a constant
independent of $\ell$. The total variation of $f_\ell$ on
$\{n_\ell,\dots,m_\ell+1\}$ is then bounded independently of $\ell$, and
\eqref{eq:small} gives
\begin{equation}\label{eq:shift}
 \mathbf E_\ell\bigl(f_\ell(j+1)-f_\ell(j)\bigr)\to0 .
\end{equation}
For fixed $s\in\Z$ we have $\sum_{j\in I_\ell}\lambda_{j+s}\to\delta$,
because the sum changes by at most $2\abs s$ terms, each of which tends to
$0$. By~\eqref{eq:norms} and~\eqref{eq:pairs}, the fact applies to
$f(j)=\norm{x_{j+s}}^2$ and to $f(j)=\norm{x_{j+s}-x_{j+t}}^2$ for fixed
$s,t\in\Z$. By polarization it also gives
\begin{equation}\label{eq:stationary}
 \mathbf E_\ell\ip{x_{j+s+1}}{x_{j+t+1}}
 -\mathbf E_\ell\ip{x_{j+s}}{x_{j+t}}\to0 .
\end{equation}

\subsection{The spectral measure}

The number $\delta$ is fixed until Section~\ref{sec:end}. The objects
constructed below depend on it. By a diagonal argument we pass to a
subsequence of $(I_\ell)$ along which the weak limits
\[
 M_s=\operatorname*{w-lim}_{\ell\to\infty}\mathbf E_\ell\,x_{j+1+s}
 \in H\qquad(s\in\Z)
\]
and the limits of $\mathbf E_\ell\ip{x_{j+1+s}}{x_{j+1+t}}$ exist for all
$s,t\in\Z$. By~\eqref{eq:stationary}, the latter limits depend only on
$s-t$. We denote them by $\rho(s-t)$. For complex numbers $c_s$, finitely
many of them nonzero,
\[
 \sum_{s,t}c_s\overline{c_t}\,\rho(s-t)
 =\lim_{\ell\to\infty}\mathbf E_\ell
 \Bigl\lVert\sum_sc_sx_{j+1+s}\Bigr\rVert^2\ge0,
\]
where the norm is taken in the complexification $H_{\mathbb C}$ of $H$. By
Herglotz's theorem there is a positive measure $\mu$ on
$\T=\R/2\pi\Z$ with $\rho(s)=\int e^{\ii s\theta}\,d\mu(\theta)$ and
$\mu(\T)=\rho(0)\le R^2$. Since the norm is weakly lower semicontinuous,
the Cauchy-Schwarz inequality gives
\begin{equation}\label{eq:dominate}
 \Bigl\lVert\sum_sc_sM_s\Bigr\rVert
 \le\Bigl\lVert\sum_sc_se^{\ii s\theta}\Bigr\rVert_{L^2(\mu)} .
\end{equation}
Trigonometric polynomials are dense in $L^2(\mu)$. Hence there is a linear
contraction $L\colon L^2(\mu)\to H_{\mathbb C}$ with
$L(e^{\ii s\theta})=M_s$ for $s\in\Z$. Let $Q=L(\mathbf 1_{\{0\}})$, where
$\mathbf 1_{\{0\}}$ is the indicator function of $\theta=0$. Then
$\norm Q\le R$. In the following lemmas $k$ and $\ell$ run through the same
subsequence. We first let $\ell\to\infty$ with $k$ fixed, and then
$k\to\infty$.

\begin{lemma}\label{lem:almostfixed}
$M_0\in C$, $\norm{M_0}\le R$ and
$\norm{TM_0-M_0}^2\le2\ip{M_0}{M_0-M_{-1}}$.
\end{lemma}

\begin{proof}
The first two assertions hold because $C$ and the closed ball of radius
$R$ are convex and weakly closed. By~\eqref{eq:point} with $q=M_0$,
\[
 \norm{x_{j+1}}^2-2\ip{x_{j+1}}{TM_0}+\norm{TM_0}^2
 \le\norm{x_j}^2-2\ip{x_j}{M_0}+\norm{M_0}^2+12R^2\lambda_j .
\]
Apply $\mathbf E_\ell$ and let $\ell\to\infty$. The terms
$\norm{x_{j+1}}^2$ and $\norm{x_j}^2$ cancel in the limit
by~\eqref{eq:shift}. We obtain
$\norm{TM_0}^2-2\ip{M_0}{TM_0}\le\norm{M_0}^2-2\ip{M_{-1}}{M_0}$. Adding
$\norm{M_0}^2$ to both sides gives the claim.
\end{proof}

\subsection{Use of the condition on exponential sums}

\begin{lemma}\label{lem:mean}
For large $k$ let $J_k=\{a_k,\dots,b_k\}\subseteq I_k$ satisfy
$\sum_{j\in J_k}\lambda_j\ge\kappa$ with $\kappa>0$ independent of $k$, and
let $\beta_j=\alpha_j^k/\sum_{h\in J_k}\alpha_h^k$ for $j\in J_k$. Then for
any integers $c_k$,
\[
 \sum_{j\in J_k}\beta_jM_{c_k-j}\to Q\quad\text{in norm as }k\to\infty .
\]
\end{lemma}

\begin{proof}
The weights $\beta_j$ are proportional to
$\lambda_j\prod_{h=j+1}^{b_k}(1-\lambda_h)$, whose sum over $J_k$ is
$1-\prod_{h\in J_k}(1-\lambda_h)\ge1-e^{-\kappa}$. Moreover,
by~\eqref{eq:S},
\[
 \sum_{j\in J_k}\lambda_j\prod_{h=j+1}^{b_k}(1-\lambda_h)
 e^{-\ii j\theta}
 =S_{b_k}(\theta)-\prod_{h\in J_k}(1-\lambda_h)\,S_{a_k-1}(\theta),
\]
and $a_k\to\infty$. By~\eqref{eq:C3}, the functions
$g_k(\theta)=\sum_{j\in J_k}\beta_je^{\ii(c_k-j)\theta}$ tend to $0$ for
each $\theta\in(0,2\pi)$. They satisfy $\abs{g_k}\le1$ and $g_k(0)=1$. By
dominated convergence $g_k\to\mathbf 1_{\{0\}}$ in $L^2(\mu)$. Applying
the contraction $L$ gives the claim.
\end{proof}

The lemma also shows that $Q$ is a limit of vectors of $H$. Hence
$Q\in H$.

\subsection{Monotone correlations}

\begin{lemma}\label{lem:monotone}
There are $\eta_k\ge0$ with $\eta_k\to9R^2\delta$ such that for all
$j\le j'$ in $I_k$ and all $s\in\Z$,
\[
 \ip{x_{j'+1}}{M_{s+j'-j}}\ge\ip{x_{j+1}}{M_s}-\eta_k .
\]
\end{lemma}

\begin{proof}
Fix $j\in I_k$ with $j<m_k$, and let $i$ range over $I_\ell$ with
$\ell\to\infty$. By~\eqref{eq:pairs},
\[
 \norm{x_{j+2}-x_{i+2+s}}^2\le\norm{x_{j+1}-x_{i+1+s}}^2
 +16R^2(\lambda_{j+1}+\lambda_{i+1+s}).
\]
Expand the squares, apply $\mathbf E_\ell$ in the variable $i$ and let
$\ell\to\infty$. The averages of $\norm{x_{i+2+s}}^2$ and
$\norm{x_{i+1+s}}^2$ cancel by~\eqref{eq:shift}, and
$\lambda_{i+1+s}\to0$ uniformly in $i\in I_\ell$. We obtain
\[
 2\ip{x_{j+2}}{M_{s+1}}-2\ip{x_{j+1}}{M_s}
 \ge\norm{x_{j+2}}^2-\norm{x_{j+1}}^2-16R^2\lambda_{j+1} .
\]
Summation from $j$ to $j'-1$ gives
\[
 \ip{x_{j'+1}}{M_{s+j'-j}}-\ip{x_{j+1}}{M_s}
 \ge\tfrac12\bigl(\norm{x_{j'+1}}^2-\norm{x_{j+1}}^2\bigr)
 -8R^2\sum_{h\in I_k}\lambda_h .
\]
Here $\norm{x_{j+1}}^2\le A+o(1)$ uniformly in $j\in I_k$ as
$k\to\infty$. By~\eqref{eq:norms},
$\norm{x_{j'+1}}^2\ge\norm{x_{m_k+1}}^2-R^2\sum_{h\in I_k}\lambda_h
\ge A-R^2\delta-o(1)$. The right-hand side is therefore at least
$-\frac12R^2\delta-8R^2\delta-o(1)$.
\end{proof}

\begin{lemma}\label{lem:key}
$\abs{\ip{M_0}{M_0-M_{-1}}}\le18R^2\delta$.
\end{lemma}

\begin{proof}
Let $J=\{a,\dots,b\}\subseteq I_k$ and $j\in J$, $s\in\Z$.
Lemma~\ref{lem:monotone}, applied to the pairs $a\le j$ and $j\le b$, gives
\begin{equation}\label{eq:sandwich}
 \ip{x_{a+1}}{M_{s+a-j}}-\eta_k\le\ip{x_{j+1}}{M_s}
 \le\ip{x_{b+1}}{M_{s+b-j}}+\eta_k .
\end{equation}
Fix $N\ge1$. By~\eqref{eq:small} we can choose, for large $k$, indices
$n_k=c_0<c_1<\dots<c_N=m_k$ such that each block
$J^h=\{c_{h-1},\dots,c_h\}$, $1\le h\le N$, has $\alpha^k$-mass
$\frac1N+o(1)$ as $k\to\infty$. Consecutive blocks share one index, whose
mass tends to $0$. Since $\alpha^k_j\sigma_k\le\lambda_j$, the sum of
$\lambda_j$ over $J^h$ is bounded below by a positive constant that
depends only on $\delta$ and $N$. We average~\eqref{eq:sandwich} over
$j\in J^h$ with the normalized weights and apply Lemma~\ref{lem:mean} with
$c_k=s+a$ on the left and $c_k=s+b$ on the right. Averaging the result
over $h$ we obtain
\[
 \frac1N\sum_{h=1}^N\ip{x_{c_{h-1}+1}}Q-\eta_k-o(1)
 \le\mathbf E_k\ip{x_{j+1}}{M_s}
 \le\frac1N\sum_{h=1}^N\ip{x_{c_h+1}}Q+\eta_k+o(1).
\]
The two sums do not depend on $s$, and their difference telescopes. It is
at most $\frac1N\ip{x_{c_N+1}-x_{c_0+1}}Q\le\frac2NR^2$. The numbers
$\mathbf E_k\ip{x_{j+1}}{M_0}$ and $\mathbf E_k\ip{x_{j+1}}{M_{-1}}$
therefore differ by at most $\frac2NR^2+2\eta_k+o(1)$. As $k\to\infty$
they tend to $\ip{M_0}{M_0}$ and $\ip{M_0}{M_{-1}}$. Hence
$\abs{\ip{M_0}{M_0-M_{-1}}}\le\frac2NR^2+18R^2\delta$ for every $N$.
\end{proof}

\subsection{End of the proof}\label{sec:end}

By Lemmas~\ref{lem:almostfixed} and~\ref{lem:key}, for each
$\delta\in(0,1]$ there is a point $M^{(\delta)}=M_0\in C$ with
\[
 \norm{M^{(\delta)}}\le R,\qquad
 \norm{TM^{(\delta)}-M^{(\delta)}}^2\le36R^2\delta,\qquad
 \ip u{M^{(\delta)}}\ge\tfrac12A,
\]
where the last inequality is~\eqref{eq:lower}. Let $\delta_r\to0$ be such
that $M^{(\delta_r)}$ converges weakly to some $q\in C$. Since
$TM^{(\delta_r)}-M^{(\delta_r)}\to0$, the demiclosedness
principle~\cite{Browder68} gives $Tq=q$. Moreover
$\ip uq\ge\frac12A>0$, which contradicts~\eqref{eq:VI}. Hence $A=0$ and
$x_n\to0$. This proves sufficiency in Theorem~\ref{thm:main} when
$\dim H\ge2$.

Let $H=\R$, $\lambda_n\in(0,1)$, and assume that $\sum\lambda_n=\infty$ and
$S_n(\pi)\to0$.
Then~\eqref{eq:C12} holds by Lemma~\ref{lem:redundant}.
Condition~\eqref{eq:C3} was used above only in Lemma~\ref{lem:mean}, where
convergence for $\mu$-almost every $\theta\ne0$ is enough. We show that
$\mu$ is concentrated on $\{0,\pi\}$. Let $\Omega$ be the compact set of
limit points of $(x_n)$. We have $x_{n+1}-Tx_n\to0$. If
$x_{n_i}\to\omega$, then $x_{n_i+1}\to T\omega$, and every limit point of
$(x_{n_i-1})$ is mapped to $\omega$ by $T$. Hence $T(\Omega)=\Omega$. A
nonexpansive map of a compact metric space onto itself is an
isometry~\cite{FH36}. An isometry of a compact subset of $\R$ onto itself
is the restriction of the identity or of a reflection, so $T^2$ is the
identity on $\Omega$. The distance from $x_n$ to $\Omega$ tends to $0$,
and $x_{n+2}-T^2x_n\to0$. Consequently $x_{n+2}-x_n\to0$. It follows that
$\rho(2)=\rho(0)$, that is, $\int\abs{e^{2\ii\theta}-1}^2\,d\mu=0$. \qed

\section{Examples and consequences}\label{sec:examples}

\subsection{Known conditions}

\begin{proposition}\label{prop:known}
Assume~\eqref{eq:C12}. Then~\eqref{eq:C9} is equivalent to
\begin{equation}\label{eq:variation}
 v_n=\sum_{k=1}^n\abs{\lambda_k-\lambda_{k-1}}
 \prod_{j=k+1}^n(1-\lambda_j)\to0,
\end{equation}
and these conditions imply~\eqref{eq:C3}. Condition~\eqref{eq:variation} is
satisfied if $\sum\abs{\lambda_{n+1}-\lambda_n}<\infty$, and, for positive
$\lambda_n$, also if $\lambda_n/\lambda_{n+1}\to1$.
\end{proposition}

\begin{proof}
Write $W_k=w_{k,n}$ and $z=e^{-\ii\theta}$. Then
\[
 (1-z)S_n(\theta)=W_0+\sum_{k=1}^n(W_k-W_{k-1})z^k-W_nz^{n+1},
\]
\[
 W_k-W_{k-1}=(\lambda_k-\lambda_{k-1}+\lambda_{k-1}\lambda_k)
 \prod_{j=k+1}^n(1-\lambda_j).
\]
By~\eqref{eq:C12} each $W_k$ with fixed $k$ tends to $0$ as $n\to\infty$,
and $W_n=\lambda_n\to0$. Since $\sum_kW_k\le1$ and $\lambda_{k-1}\to0$, the
sum $\sum_{k=1}^n\lambda_{k-1}W_k$ tends to $0$. The second formula shows
that~\eqref{eq:C9} and~\eqref{eq:variation} are equivalent, and the first
one shows that they imply~\eqref{eq:C3}. If
$\sum\abs{\lambda_{n+1}-\lambda_n}<\infty$, then $v_n\to0$ because each
product with fixed $k$ tends to $0$. If
$\abs{\lambda_k-\lambda_{k-1}}\le\varepsilon_k\lambda_k$ with
$\varepsilon_k\to0$, then $v_n\le\sum_k\varepsilon_kW_k\to0$.
\end{proof}

The sufficiency of~\eqref{eq:C9} and its consequences in
Proposition~\ref{prop:known} are known~\cite{Wittmann92,Xu02,Suzuki09}.
The proposition shows that they follow from Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:suzuki}
Let $(\lambda_n)$ be a sequence in $[0,1]$ that is not identically zero.
Condition~\eqref{eq:C8} holds for all $m$ and $r$ if and only if
$S_n(\theta)\to0$ for every $\theta\in(0,2\pi)$ such that $\theta/2\pi$ is
rational.
\end{proposition}

\begin{proof}
Let $\gamma_{r,n}$ be the sum in~\eqref{eq:C8} for a fixed $m$. For
integers $p$,
\[
 S_n(2\pi p/m)=\sum_{r=0}^{m-1}\gamma_{r,n}e^{-2\pi\ii pr/m},\qquad
 \gamma_{r,n}=\frac1m\sum_{p=0}^{m-1}S_n(2\pi p/m)e^{2\pi\ii pr/m}.
\]
If~\eqref{eq:C8} holds, the first formula gives $S_n(2\pi p/m)\to0$ for
$0<p<m$. Conversely, assume that $S_n(\theta)\to0$ for the angles in the
proposition. They are dense in $(0,2\pi)$, so $\sum\lambda_n=\infty$ by
Lemma~\ref{lem:redundant}, and
$S_n(0)=1-\prod_{j=0}^n(1-\lambda_j)\to1$. The second formula
gives~\eqref{eq:C8}.
\end{proof}

Suzuki's formulation of~\eqref{eq:C8} contains an additional weight
$\prod_{j\le n}(1-\lambda_j)$ for the starting point. This weight tends to
$0$ under either of the two conditions in Proposition~\ref{prop:suzuki}, so
the formulations are equivalent.

\subsection{Perturbations of the sequence \texorpdfstring{$1/(n+2)$}{1/(n+2)}}

\begin{proposition}\label{prop:perturb}
Let $0<c<1$, let $\abs{e_n}\le c$ and
$\frac1n\sum_{k\le n}e_k\to0$, and let $\lambda_n=(1+e_n)/(n+2)$. For every
$\theta\in(0,2\pi)$,
\[
 S_n(\theta)-\frac1n\sum_{k=1}^ne_ke^{-\ii k\theta}\to0 .
\]
Hence $(\lambda_n)$ is acceptable in Hilbert spaces of dimension at least
two if and only if the averages $\frac1n\sum_{k=1}^ne_ke^{-\ii k\theta}$
tend to $0$ for every $\theta\in(0,2\pi)$.
\end{proposition}

\begin{proof}
Condition~\eqref{eq:C12} holds. Let $0<\varepsilon<1$. By partial summation
and the assumption on the means of $(e_k)$,
$\sum_{j=k+1}^ne_j/(j+2)\to0$ as $n\to\infty$, uniformly for
$\varepsilon n\le k\le n$. Hence
$\prod_{j=k+1}^n(1-\lambda_j)=\frac kn(1+o(1))$ and
$\lambda_k\prod_{j=k+1}^n(1-\lambda_j)=\frac1n(1+e_k)+o(\frac1n)$,
uniformly for $\varepsilon n\le k\le n$. The terms of~\eqref{eq:S} with
$k<\varepsilon n$ have total modulus at most
$\prod_{\varepsilon n\le j\le n}(1-\lambda_j)=\varepsilon+o(1)$, and
$\frac1n\sum_{k<\varepsilon n}(1+\abs{e_k})\le2\varepsilon+o(1)$.
Therefore
\[
 \limsup_{n\to\infty}\Bigl\lvert S_n(\theta)
 -\frac1n\sum_{k=1}^n(1+e_k)e^{-\ii k\theta}\Bigr\rvert\le3\varepsilon .
\]
Since $\varepsilon$ is arbitrary and $\sum_{k\le n}e^{-\ii k\theta}$ is
bounded in $n$, the first assertion follows. The second one follows from
Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}\label{cor:examples}
Let $0<c<1$.
\begin{enumerate}
\item[\textup{(i)}] If $(t_n)$ is the Thue-Morse sequence with values
$\pm1$, then $\lambda_n=(1+ct_n)/(n+2)$ is acceptable.
\item[\textup{(ii)}] If $(\varepsilon_n)$ are independent random signs,
then $\lambda_n=(1+c\varepsilon_n)/(n+2)$ is acceptable almost surely.
\item[\textup{(iii)}] If $\varphi\in(0,2\pi)$, then
$\lambda_n=(1+c\cos n\varphi)/(n+2)$ is not acceptable in dimension at
least two. For this sequence the iteration fails to converge for the
rotation of the plane by the angle $\varphi$.
\end{enumerate}
In \textup{(i)} and \textup{(ii)}, condition~\eqref{eq:C9} fails, almost
surely in the case of \textup{(ii)}. In \textup{(iii)},
condition~\eqref{eq:C8} holds if $\varphi/2\pi$ is irrational.
\end{corollary}

Hence Wittmann's condition~\eqref{eq:C9} is not necessary, and Suzuki's
condition~\eqref{eq:C8} is not sufficient. For $\varphi=\pi$ the sequence
in~(iii) alternates between $(1\pm c)/(n+2)$. An alternating sequence of
this kind is Suzuki's second counterexample to the sufficiency
of~\eqref{eq:C12} \cite[Example~5]{Suzuki09}.

\begin{proof}
For (i), there is $\gamma<1$ such that
\[
 \sup_\theta\Bigl\lvert\sum_{k\le n}t_ke^{-\ii k\theta}\Bigr\rvert
 =O(n^{\gamma})
\]
by a theorem of Gelfond~\cite{Gelfond68}; one can take
$\gamma=\log3/\log4$. For (ii), the corresponding supremum for
$(\varepsilon_k)$ is almost surely $O(\sqrt{n\log n})$ by the
Salem-Zygmund theorem~\cite{SZ54}. In both
cases Proposition~\ref{prop:perturb} applies; the value $\theta=0$ gives
the assumption on the means. For (iii), the means of $\cos k\varphi$ tend
to $0$, whereas $\frac1n\sum_{k\le n}\cos(k\varphi)e^{-\ii k\varphi}$ tends
to $\frac12$ if $\varphi\ne\pi$ and to $1$ if $\varphi=\pi$. The formula
$\abs{x_{n+1}}=\abs{S_n(\varphi)}$ from Section~\ref{sec:necessity} shows
that the iteration for the rotation by $\varphi$ with $x_0=0$ and
$\abs u=1$ does not converge to $0$. Since $x_{n+1}-Tx_n\to0$, the limit
of a convergent iteration is a fixed point of $T$, and $0$ is the only
one. The iteration therefore diverges.

If $\varphi/2\pi$ is irrational and $\theta/2\pi$ is rational, then
$\theta\pm\varphi\notin2\pi\Z$, and
$\frac1n\sum_{k\le n}\cos(k\varphi)e^{-\ii k\theta}\to0$.
Propositions~\ref{prop:perturb} and~\ref{prop:suzuki} give~\eqref{eq:C8}.

It remains to show that~\eqref{eq:C9} fails in (i) and (ii). By
Proposition~\ref{prop:known} we may consider~\eqref{eq:variation}. The
products in~\eqref{eq:variation} are
$\frac kn(1+o(1))$ uniformly for $\frac n2\le k\le n$. If
$e_k\ne e_{k-1}$, then $\abs{\lambda_k-\lambda_{k-1}}
\ge\frac{2c}{k+2}-O(k^{-2})$. The proportion of such indices $k$ in
$[\frac n2,n]$ is bounded below for the Thue-Morse sequence, which has no
three equal consecutive terms, and almost surely for random signs. Hence
$v_n$ does not tend to $0$.
\end{proof}

\subsection{Averaged maps}

\begin{remark}\label{rem:averaged}
Suppose that $T=(1-\kappa)I+\kappa V$ with $0<\kappa<1$ and $V\colon C\to C$
nonexpansive. Chidume and Chidume~\cite{CC06} and Suzuki~\cite{Suzuki07}
proved, in classes of Banach spaces that include Hilbert spaces, that
\eqref{eq:C12} alone implies strong convergence for such maps. In Hilbert
spaces this also follows from Section~\ref{sec:sufficiency}. With $T0=0$
we have $V0=0$ and
$\norm{Tx}^2\le\norm x^2-\frac{1-\kappa}\kappa\norm{x-Tx}^2$. Since
$\norm{x_{j+1}}^2\le\norm{Tx_j}^2+R^2\lambda_j$ and
$\norm{x_{j+1}-Tx_j}\le2R\lambda_j$, it follows from~\eqref{eq:shift} that
$\mathbf E_\ell\norm{x_{j+1}-x_j}^2\to0$, hence $\rho(1)=\rho(0)$, and
$\mu$ is concentrated at $\theta=0$. Condition~\eqref{eq:C3} is then not
needed in Lemma~\ref{lem:mean}.
\end{remark}

\begin{remark}
The proof uses the inner product in the polarization
identity~\eqref{eq:stationary}, in the construction of $\mu$ and in
Lemma~\ref{lem:monotone}. We do not know whether~\eqref{eq:C3}
suffices in every uniformly smooth Banach space.
\end{remark}

\section{Formal verification}

A Lean formalization accompanies this paper.\footnote{%
\url{https://github.com/bogdan27182/hr-papers}}
It covers
Theorem~\ref{thm:main}, Corollary~\ref{cor:test},
Propositions~\ref{prop:known}, \ref{prop:suzuki} and~\ref{prop:perturb},
and parts (i) and (iii) of Corollary~\ref{cor:examples}. The formal proof
follows Sections~\ref{sec:necessity} and~\ref{sec:sufficiency}. It includes
a proof of Herglotz's theorem for real even sequences, and it replaces
subsequences by ultrafilters. For $H=\R$ and for the Thue-Morse sequence it
uses direct arguments instead of the theorems of Freudenthal and Hurewicz
and of Gelfond. The proofs use only the standard axioms of Lean and the
library Mathlib. Part (ii) of Corollary~\ref{cor:examples} and the remarks
are not formalized.

\section*{Acknowledgment}
The theorem, the proofs, the Lean formalization and the first draft of this
paper were produced with an AI assistant. The author is responsible for
reviewing the mathematical arguments and the results.

\end{document}